\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\sinc}{\operatorname{sinc}}

\newcommand{\dvol}{\,\mathrm d}
\title{A Sharp Phase--Dephasing Tradeoff for Rapid Synchronous Control of a Scalar Vacuum Mediator}
\author{Lin Tao\\Independent researcher, Shanghai, China}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider two gapless qubits coupled linearly to the vacuum of a massless scalar field in four-dimensional Minkowski spacetime. The qubits undergo synchronous periodic square-wave sign reversals with full period \(h\) and a fixed smooth compact time envelope. Their identical compact radial spatial smears may shrink at an arbitrary rate as \(h\to0\), but remain disjoint at fixed center distance \(L\). We derive the exact reduced channel and prove that its coherent \(ZZ\) angle \(\theta\) and the one-sign local dephasing exponent \(\Gamma\) obey
\[
 |\theta|\le \frac{h}{2\pi L}\Gamma+C_p h^p
 \qquad(p>0),
\]
uniformly in the spatial scale. Bounded dephasing therefore forces a vanishing angle of order at most \(h\). This order is attainable: a fixed smooth shell-convolved radial profile and a commensurately tuned shrinking radius yield a nonzero limit of \(\theta/h\) and a finite positive limit of \(\Gamma\). The restriction follows from exact causal transfer and vacuum spectral densities, rather than an instantaneous interaction or a minimum pulse spacing. It concerns the specified scalar model and control family only.
\end{abstract}

\section{Setting and main result}
Simultaneously reversing both longitudinal qubit operators preserves their instantaneous product. This algebra does not determine the mediated phase for a propagating field: the two source factors of a retarded interaction are evaluated at different times. A causal field can generate a coherent two-qubit angle after light contact while also producing decoherence through its vacuum fluctuations. The question here is whether rapid synchronous reversals can keep that angle finite while local vacuum dephasing stays bounded, even when the source size is varied jointly with the reversal period.

General exact gapless-detector evolution and Gaussian reduced-channel formulas are available in the scalar theory \cite{Perche}. Field-mediated phases and the distinction between causal time ordering and a separate commutator of integrated sources are also central to the source-current formulation of \cite{DiBiagio}. Our contribution is an explicit full-spectrum restriction for disjoint compact radial profiles and rapid balanced control, together with a matching-order family in which the field smearing scale tends to zero. We give a self-contained derivation of the channel to fix all signs and constants.

Set \(c=\hbar=1\). The free real massless scalar \(\phi\) is in its Minkowski Fock vacuum. Qubits \(A,B\) have no gap, no direct mutual interaction, fixed centers \(x_A,x_B\in\R^3\), and \(L=|x_A-x_B|>0\). Their longitudinal observables \(Z_A,Z_B\) have eigenvalues \(\pm1\). Fix a real, nonnegative normalized radial \(f\in C_c^\infty(\R^3)\), supported in the closed unit ball. For \(0<a<L/2\) let
\[
 f_{a,j}(x)=a^{-3}f((x-x_j)/a),\qquad
 \phi_j(t)=\int_{\R^3} f_{a,j}(x)\phi(t,x)\dvol^3x.
\]
The smears are disjoint. Fix a real coupling \(g\), a real envelope \(\chi\in C_c^\infty(\R)\), and a finite observation interval containing its support. The toggling-frame interaction of the synchronous sign reversals is
\begin{equation}
 H_I(t)=g y_h(t)(Z_A\phi_A(t)+Z_B\phi_B(t)),\qquad
 y_h(t)=\chi(t)q(t/h),\qquad q(u)=\operatorname{sgn}\sin(2\pi u).
 \label{eq:model}
\end{equation}
In particular, \(h\) is the \emph{full period}, so consecutive flips are separated by \(h/2\). Values of \(q\) at its jumps have no effect. The initial state is a product of the vacuum and an arbitrary two-qubit density matrix. No weak coupling, Markov or point-source approximation is used. Throughout a given limiting family \(L,g,f,\chi\) and the observation horizon are fixed; only the common scale \(a\) may depend on \(h\).

Use unnormalized positive-sign Fourier transforms
\[
 Y_h(\omega)=\int_\R e^{i\omega t}y_h(t)\dvol t,\qquad
 F(s)=\int_{\R^3}e^{is\hat e\cdot x}f(x)\dvol^3x
\]
with any unit vector \(\hat e\). Radiality makes \(F\) independent of \(\hat e\), real and even, and normalization gives \(F(0)=1\), \(|F|\le1\). Smooth compact support implies rapid decrease of \(F\) in its argument. Let \(\theta_{h,a}\) be the coefficient in the coherent unitary \(\exp(i\theta_{h,a} Z_A Z_B)\) and \(\Gamma_{h,a}\) the negative logarithm of the magnitude multiplier on an off-diagonal matrix element whose signs differ on exactly one qubit. These are fixed by the exact channel in Section~\ref{sec:channel}.

\begin{theorem}[Uniform tradeoff and sharp order]\label{thm:main}
For every \(p>0\) there exist \(C_p<\infty\) and \(h_0>0\), depending on the fixed \(p,L,g,\chi\) but independent of \(a\in(0,L/2)\), such that
\begin{equation}
 \boxed{\displaystyle |\theta_{h,a}|\le
 \frac{h}{2\pi L}\Gamma_{h,a}+C_p h^p }
 \quad(0<h<h_0).
 \label{eq:bound}
\end{equation}
Consequently any admissible \(a(h)\) with bounded \(\Gamma_{h,a(h)}\) has \(\theta_{h,a(h)}=O(h)\); if \(\Gamma_{h,a(h)}\to0\), then \(\theta_{h,a(h)}=o(h)\). Along any sequence with \(|\theta_{h,a(h)}|\ge\theta_*>0\), eventually \(\Gamma_{h,a(h)}\ge\pi L\theta_*/h\).

If \(g\ne0\) and the observation interval has length exceeding \(L\), there are one fixed smooth normalized radial profile, one fixed nonnegative smooth envelope, and an admissible shrinking-scale sequence with \(h=L/N\), \(N\in\mathbb N\), for which \(\Gamma_{h,a(h)}\) tends to a finite positive constant and \(\theta_{h,a(h)}/h\) tends to a finite positive constant. Thus the order \(h\) at bounded dephasing cannot generally be improved. This sharpness is existential, not a claim of universal saturation or an optimal numerical prefactor.
\end{theorem}
The positivity of a limiting angle in the second assertion uses a fixed envelope whose time translation by distance \(L\) overlaps it. It is not claimed for envelopes supported entirely before possible light contact.

\section{Exact evolution and operational normalization}\label{sec:channel}
Use the mode expansion and commutator
\begin{align}
 \phi(t,x)&=\int\frac{\dvol^3k}{(2\pi)^3\sqrt{2|k|}}
 \bigl(b(k)e^{-i|k|t+ik\cdot x}+b^\dagger(k)e^{i|k|t-ik\cdot x}\bigr),\\
 [b(k),b^\dagger(k')]&=(2\pi)^3\delta^3(k-k').
\end{align}
It follows that
\begin{equation}
 [\phi(t,x),\phi(s,x')]=-i\int\frac{\dvol^3k}{(2\pi)^3|k|}
 \sin(|k|(t-s))e^{ik\cdot(x-x')}.
 \label{eq:comm}
\end{equation}
For \(\tau=t-s\), \(r=|x-x'|>0\), multiplying by \(i\) and integrating the angles gives the distribution
\[
 \frac{1}{2\pi^2 r}\int_0^\infty\sin(k\tau)\sin(kr)\dvol k
 =\frac{\delta(\tau-r)-\delta(\tau+r)}{4\pi r}.
\]
Thus the retarded part is the positive-time-wave-operator Green function
\begin{equation}
 G^+(\tau,r)=\frac{\delta(\tau-r)}{4\pi r},\qquad
 K_{ij,a}(\tau)=\iint f_{a,i}(x)f_{a,j}(x')G^+(\tau,|x-x'|)
 \dvol^3x\,\dvol^3x'.
 \label{eq:kernel}
\end{equation}
For \(i\ne j\), \(K_{ij,a}\) is a positive finite measure supported in
\([L-2a,L+2a]\subset(0,\infty)\). Reciprocity gives \(K_{AB,a}=K_{BA,a}\).
For fixed positive \(a\), even the self measure has finite mass, since
\(|x-x'|^{-1}\) is locally integrable against smooth bounded compact spatial densities.

The time-ordered exponential of \eqref{eq:model} is exactly a displacement and a qubit-only phase. In a simultaneous \(Z\)-eigenspace the field commutator is central, so the Weyl product formula reduces the ordered product to its linear term \(-i\int H_I\) and the central quadratic term
\(-\tfrac12\int_{t>s}[H_I(t),H_I(s)]\dvol t\,\dvol s\). This statement also holds for the square wave: at each fixed \(a>0\) the one-particle vectors of the smeared fields are bounded and continuous in time, since the radial on-shell density is proportional to \(\omega\) near zero and \(F(a\omega)\) is rapidly decreasing at infinity. Time-step approximations of bounded compactly supported \(y_h\) converge in \(L^1\); the corresponding mode-vector integrals converge in norm. The ordered commutator pairings converge by the bounded continuous smeared commutator at fixed \(a\). Strong continuity of Weyl operators establishes convergence of the ordered products in each of the four sectors, without a formal unbounded-operator Magnus series assumption.

Define \(X_j=g\int y_h(t)\phi_j(t)\dvol t\). In the ordered region \([\phi_i(t),\phi_j(s)]=-iK_{ij,a}(t-s)\). The two cross terms cancel the factor \(1/2\) and produce \(+iZ_A Z_B\theta_{h,a}\); the self terms are scalar phases since \(Z_j^2=I\). Up to their common phase,
\begin{equation}
 U= e^{i\theta_{h,a}Z_A Z_B}\,
 e^{-i(Z_AX_A+Z_BX_B)},\qquad
 \theta_{h,a}=g^2\int_{\R^2} y_h(t)y_h(s)K_{AB,a}(t-s)\dvol t\,\dvol s.
 \label{eq:unitary}
\end{equation}
No limit for the common scalar phase as \(a\to0\) is required. The full-time commutator of \(X_A,X_B\) vanishes: the space-integrated commutator \eqref{eq:comm} is odd in \(t-s\) and the product of time controls is symmetric. This does not cancel its restriction to the ordered triangle in \eqref{eq:unitary}.

Let \(V_{ij}=\langle(X_iX_j+X_jX_i)/2\rangle_0\) be the vacuum covariance. The positive-frequency two-point expansion, with measure \(\dvol^3k/((2\pi)^3 2|k|)\), and the spatial angular integral \(\int_{S^2}e^{i\omega\hat k\cdot(x_i-x_j)}\dvol\hat k=4\pi\sinc(\omega|x_i-x_j|)\) give
\begin{align}
 V_{AA}=V_{BB}&=\frac{g^2}{4\pi^2}\int_0^\infty
 \omega |Y_h(\omega)|^2 |F(a\omega)|^2\dvol\omega,\\
 V_{AB}&=\frac{g^2}{4\pi^2}\int_0^\infty
 \omega |Y_h(\omega)|^2 |F(a\omega)|^2\sinc(\omega L)\dvol\omega .
 \label{eq:crosscov}
\end{align}
Here \(\sinc u=\sin u/u\), including value 1 at zero. The covariance is positive semidefinite, also directly by \(|\sinc|\le1\) pointwise. All integrals converge for fixed positive \(a\), even with discontinuous \(q\). For sign vectors \(z,z'\in\{\pm1\}^2\) the exact reduced channel is
\begin{equation}
 \rho'_{z,z'}=\rho_{z,z'}\exp\!\left\{
 i\theta_{h,a}(z_Az_B-z'_Az'_B)
 -\tfrac12(z-z')^T V(z-z')\right\}.
 \label{eq:channel}
\end{equation}
Indeed \([X_A,X_B]=0\) gives no extra Weyl-product phase, and the vacuum Weyl characteristic function is \(\langle e^{-iX}\rangle_0=e^{-\langle X^2\rangle_0/2}\) for any real linear combination of the \(X_j\), as follows by normal ordering the displacement. Thus the operational local exponent is \(2V_{AA}=2V_{BB}\), not \(V_{AA}\):
\begin{equation}
 \boxed{\displaystyle
 \Gamma_{h,a}=\frac{g^2}{2\pi^2}\int_0^\infty
 \omega |Y_h(\omega)|^2|F(a\omega)|^2\dvol\omega .}
 \label{eq:gamma}
\end{equation}
For an off-diagonal entry changing only one sign the noise multiplier is precisely \(e^{-\Gamma_{h,a}}\). No cross noise has been dropped.

\section{Exact exterior radial transfer}
A geometric reduction of the full spatial pairing yields an exact transfer formula. Write \(X,Y\) for independent random vectors of density \(a^{-3}f(\cdot/a)\), \(D=X-Y\), and choose the unit vector \(e=(x_A-x_B)/L\). The difference law is radial and \(R=|D|\le2a<L\). Conditional on \(R=r>0\), the polar cosine \(e\cdot D/r\) is uniform on \([-1,1]\). Thus the causal distance \(T=|Le+D|\), with \(T^2=L^2+r^2+2Lr(e\cdot D/r)\), has density \(T/(2Lr)\) on \([L-r,L+r]\). The true radial factor in \eqref{eq:kernel} multiplies the distance density by \(1/(4\pi T)\), leaving the uniform density \(1/(8\pi Lr)\) there. It follows that for every bounded test function \(\psi\),
\begin{equation}
 \int\psi(\tau)\,K_{AB,a}(\dvol\tau)
 =\frac{1}{4\pi L}\,\mathbb E\big[\psi(L+e\cdot D)\big].
 \label{eq:distance}
\end{equation}
The same identity holds by the evident limit at \(r=0\). Strict disjointness ensures the distance interval is wholly positive. This is a measure equality including the distribution of light-travel times, not a single-delay approximation. Taking the time Fourier transform gives
\begin{equation}
 \widehat K_{AB,a}(\omega)=
 \frac{e^{i\omega L}}{4\pi L}|F(a\omega)|^2 .
 \label{eq:transfer}
\end{equation}
In particular the kernel mass is \(1/(4\pi L)\) and its form factor is exact, including every zero.

Equivalently, the exterior angular average of the outgoing Helmholtz kernel obeys, for \(R_*>r\ge0\),
\begin{align}
 \frac{1}{4\pi}\int_{S^2}\frac{e^{i\omega|R_*e-r\hat n|}}{4\pi|R_*e-r\hat n|}
 \dvol\hat n
 &=\frac{1}{8\pi R_*r}\int_{R_*-r}^{R_*+r} e^{i\omega u}\dvol u\nonumber\\
 &=\frac{e^{i\omega R_*}}{4\pi R_*}\sinc(\omega r).
 \label{eq:angle}
\end{align}
For \(r=0\) the relation is by continuity. The change of polar variable is the same distance calculation above; a double spherical average of the radial profiles gives \eqref{eq:transfer}, since each integration is in the exterior of the other support.

For real \(y_h\in L^2\), its autocorrelation
\(\int y_h(t)y_h(t-\tau)\dvol t\) has Fourier transform \(|Y_h|^2\in L^1\). Pairing with the finite measure \eqref{eq:transfer} and using the oddness of the imaginary part gives from \eqref{eq:unitary}
\begin{equation}
 \boxed{\displaystyle
 \theta_{h,a}=\frac{g^2}{4\pi^2 L}\int_0^\infty
 |Y_h(\omega)|^2|F(a\omega)|^2\cos(\omega L)\dvol\omega .}
 \label{eq:theta}
\end{equation}
The doubled positive-frequency integral contains the same full smearing factor as \eqref{eq:gamma}; the difference is an extra power of \(\omega\) for the local vacuum noise. If the temporal support has diameter less than \(L-2a\), \eqref{eq:kernel}--\eqref{eq:unitary} give \(\theta_{h,a}=0\) exactly. This is a restriction on the support of the complete interaction, not a lower bound on the spacing of its sign reversals.

\section{Uniform estimate over all spatial scales}
Write \(q(u)=\sum_{n\in\mathbb Z}c_n e^{-2\pi inu}\), where \(c_0=0\), \(c_n=2i/(\pi n)\) for odd \(n\) and \(c_n=0\) for nonzero even \(n\) (by the two half-period integrals). The square-wave series converges in \(L^2\) on the period; multiplication by the bounded fixed compact envelope gives convergence in \(L^2(\R)\) and \(L^1(\R)\) for each fixed \(h\), by covering its support by finitely many periods. Therefore
\begin{equation}
 Y_h(\omega)=\sum_{n\ne0} c_n\widehat\chi(\omega-2\pi n/h).
 \label{eq:series}
\end{equation}
The transformed series is absolutely convergent at each \(\omega\) by smooth compact support, in contrast to the bare square-wave series. For \(|\omega|\le\pi/h\) and \(n\ne0\), \(|\omega-2\pi n/h|\ge\pi|n|/h\). For every integer \(k\ge1\) integrations by parts in \(\chi\) give
\begin{equation}
 \sup_{|\omega|\le\pi/h}|Y_h(\omega)|\le A_k h^k,\qquad
 A_k=\frac{\|\chi^{(k)}\|_1}{\pi^k}\sum_{n\ne0}|c_n||n|^{-k}<\infty .
 \label{eq:low}
\end{equation}
This estimate controls an expanding frequency band. In particular \(|F|\le1\) implies
\begin{equation}
 \int_0^{\pi/h}|Y_h|^2|F(a\omega)|^2\dvol\omega\le\pi A_k^2 h^{2k-1},
 \qquad
 \int_0^{\pi/h}\omega |Y_h|^2|F(a\omega)|^2\dvol\omega
 \le\tfrac{\pi^2}{2} A_k^2 h^{2k-2}.
 \label{eq:lowint}
\end{equation}
Neither bound depends on \(a\), including arbitrarily fast shrinking scales. On the remaining band \(\omega\ge\pi/h\), use \(|\cos|\le1\) and \(1\le h\omega/\pi\) in \eqref{eq:theta}. Substitution of \eqref{eq:gamma} yields
\[
 |\theta_{h,a}|\le
 \frac{g^2 A_k^2}{4\pi L}h^{2k-1}+\frac{h}{2\pi L}\Gamma_{h,a}.
\]
Choose \(2k-1\ge p\) and small enough \(h\). This proves \eqref{eq:bound}, including \(g=0\) trivially. The conclusion \(o(h)\) for vanishing \(\Gamma\) uses \(p>1\). If a sequence satisfies \(|\theta|\ge\theta_*>0\), then eventually \(C_ph^p\le\theta_*/2\); hence \(\Gamma\ge\pi L\theta_*/h\), and the single-flip visibility is at most \(\exp(-\pi L\theta_*/h)\).

For context, splitting at \(\nu/h\) for any fixed \(0<\nu<2\pi\) instead gives coefficient \(h/(2\nu L)\), because \(|\omega-2\pi n/h|\ge(2\pi-\nu)|n|/h\) on its low band. The constants may depend on \(2\pi-\nu\); no uniform numerical-prefactor optimum is asserted. At fixed \(a>0\) both \(\theta\) and \(\Gamma\) decay faster than any power: use \eqref{eq:lowint}, the Schwartz decay of \(F(a\omega)\) on the rest, and \(\int_\R|Y_h|^2=2\pi\|\chi\|_2^2\) since \(|q|=1\) almost everywhere. This stronger fixed-scale result is not uniform when \(a\) varies.

An operational consequence follows directly from \eqref{eq:channel}. Since \(V\succeq0\), its real Gaussian characteristic function (also for singular covariance) represents the noise channel as a mixture of product local \(Z\) rotations. It maps separable states to separable states, irrespective of the cross noise. For any density matrix \(\sigma\),
\[
 \|e^{i\theta Z_A Z_B}\sigma e^{-i\theta Z_A Z_B}-\sigma\|_1
 \le 2\|e^{i\theta Z_A Z_B}-I\|\le 2|\theta|.
\]
The bound also holds with a reference system tensored onto the unitary. Thus at bounded dephasing a separable input yields an output within trace norm \(O(h)\) of a separable state. The decomposition of the noise channel is not a classical-mediator assumption; the retarded commutator remains responsible for \(\theta\). This conclusion is not a statement of exact separability for finite \(h\).

\section{Admissible sharpness construction}
Suppose the fixed observation interval is longer than \(L\). Choose once a nonnegative real smooth compact envelope within it such that
\[
 I_0=\int_\R|\widehat\chi(v)|^2\dvol v=2\pi\int\chi^2>0,\qquad
 I_L=\int_\R|\widehat\chi(v)|^2\cos(Lv)\dvol v
 =2\pi\int\chi(t)\chi(t+L)\dvol t>0.
\]
A smooth bump with a positive interval longer than \(L\) suffices. Let \(r_0=3/4\), \(d_0=1/4\). Choose a fixed nonnegative normalized radial smooth \(b\) supported in the ball of radius \(d_0\). With \(\sigma_{r_0}\) normalized surface measure on the sphere of radius \(r_0\), set \(f=\sigma_{r_0}*b\) and let \(B\) denote the radial Fourier transform of \(b\). Derivatives pass through the finite measure, so the profile \(f\) is itself smooth, compactly supported in the unit ball (not a singular shell), radial, nonnegative and normalized. In Fourier space,
\[
 F(s)=\sinc(r_0s)B(s).
\]
Moreover, \(B(\pi/r_0)\ge\cos(\pi d_0/r_0)=1/2>0\), by the nonnegative density, its unit mass and the pointwise bound on the absolute cosine arguments. In particular the first detuned harmonic will have positive weight.

Along \(h=L/N\), \(N\to\infty\) through positive integers, define
\begin{equation}
 \epsilon=\sqrt{h/L},\qquad \Omega=2\pi/h,\qquad
 a(h)=\frac{h(\pi+\epsilon)}{2\pi r_0}.
 \label{eq:scale}
\end{equation}
This radius is positive, \(O(h)\), and strictly less than \(L/2\) eventually. For each fixed \(n\ge1\) and \(v\in\R\),
\begin{equation}
 r_0a(n\Omega+v)=n\pi+n\epsilon+r_0av,
 \qquad
 \frac{F(a(n\Omega+v))}{\epsilon}\longrightarrow
 \frac{(-1)^n}{\pi}B(n\pi/r_0),
 \label{eq:pointwise}
\end{equation}
where the second statement uses \(a/\epsilon\to0\), the limit of the sinc denominator \(n\pi\) and continuity of \(B\). The construction detunes all integer harmonic zeros, not just a single approximate resonance. Define
\[
 S_j=\sum_{n\ge1}n^j |c_n|^2 B(n\pi/r_0)^2,\qquad j=0,1.
\]
Both sums are finite by the Schwartz decay of \(B\), strictly positive by the first harmonic. We prove
\begin{equation}
 \boxed{\displaystyle
 \Gamma_{h,a(h)}\longrightarrow\frac{g^2 I_0}{\pi^3L}S_1>0,\qquad
 \frac{\theta_{h,a(h)}}{h}\longrightarrow\frac{g^2 I_L}{4\pi^4L^2}S_0>0.}
 \label{eq:limits}
\end{equation}
These are genuine full integrals; the pointwise limit at each harmonic alone would be insufficient.

Partition the positive frequency axis into the low interval \([0,\Omega/2)\) and harmonic cells \(I_{n,h}=[(n-1/2)\Omega,(n+1/2)\Omega)\) for \(n\ge1\). By \eqref{eq:lowint} the low cell contributes \(o(1)\) even to the noise integral (with weight \(\omega\)) and to the phase integral divided by \(h\).
On cell \(I_{n,h}\) write \(\omega=n\Omega+v\), \(|v|\le\Omega/2\), so \eqref{eq:series} becomes
\[
 Y_h(n\Omega+v)=c_n\widehat\chi(v)+R_{n,h}(v).
\]
For all \(m\ne n\), \(|n\Omega+v-m\Omega|\ge(|m-n|-1/2)\Omega\). The bound \(|c_m|\le1\), the Schwartz decay of \(\widehat\chi\) and summation over \(m\ne n\) imply, for each integer \(k>1\), a bound uniform across \emph{all} cells (including even \(n\)):
\[
 |R_{n,h}(v)|\le C_k h^k.
\]
On each such cell \(a\omega\ge c(n-1/2)\) for some \(c>0\) independent of small \(h\), and \(\omega\le C(n+1)/h\). Consequently \(|F(a\omega)|\le C_M(1+n)^{-M}\) for every \(M>0\), using the factor \(B\) and \(|\sinc|\le1\). Since cell widths are \(O(h^{-1})\), the residual norms for the two positive weights satisfy
\begin{align}
 \sum_{n\ge1}\int_{I_{n,h}}\omega |F(a\omega)|^2 |R_{n,h}|^2\dvol\omega
 &\le C h^{2k-2}\sum_{n\ge1}(1+n)^{1-2M},\\
 \frac1h\sum_{n\ge1}\int_{I_{n,h}}|F(a\omega)|^2 |R_{n,h}|^2\dvol\omega
 &\le C h^{2k-2}\sum_{n\ge1}(1+n)^{-2M}.
 \label{eq:residual}
\end{align}
Taking \(k>1,M>2\) makes them \(o(1)\). No finite-band approximation is used.

The principal terms have the small factor \(\epsilon\) uniformly with a mild polynomial factor in \(v\): indeed
\(|\sin(n\pi+n\epsilon+r_0av)|\le n\epsilon+r_0a|v|\) and
\(r_0a(n\Omega+v)\ge c_0n\). Combining with the bounded ratio \(a/\epsilon\), the Schwartz bound on \(B\), and \(h(n\Omega+v)\le C(n+1)\) gives
\begin{equation}
 \frac{|F(a(n\Omega+v))|}{\epsilon}
 \le C_M(1+n)^{-M}(1+|v|),\qquad
 h(n\Omega+v)\le C(n+1).
 \label{eq:dom}
\end{equation}
Extend the cell integrands by zero outside \(|v|\le\Omega/2\). For the principal noise term use \(\epsilon^2=h/L\); \eqref{eq:dom} gives a fixed integrable majorant on counting measure in \(n\) times Lebesgue measure in \(v\):
\[
 C(1+n)^{1-2M}|c_n|^2(1+|v|)^2|\widehat\chi(v)|^2.
\]
For the scaled unsigned phase term the same bound holds without the factor \((1+n)\). Both principal weighted norms are thus uniformly bounded; Cauchy--Schwarz with \eqref{eq:residual} makes their mixed residual terms vanish too, including those in the signed phase integral where \(|\cos|\le1\).

At fixed \(n,v\), \((n\Omega+v)\epsilon^2\to2\pi n/L\) and \(\epsilon^2/h=1/L\). Commensuration \(h=L/N\) gives exactly
\(\cos\big(L(n\Omega+v)\big)=\cos(2\pi n N+Lv)=\cos(Lv)\).
Consequently the pointwise limit of the sinc-detuned profile and dominated convergence on the full product measure imply
\begin{align}
 \int_0^\infty\omega|Y_h(\omega)|^2|F(a\omega)|^2\dvol\omega
 &\longrightarrow \frac{2 I_0}{\pi L}S_1,\\
 \frac1h\int_0^\infty |Y_h(\omega)|^2 |F(a\omega)|^2
 \cos(\omega L)\dvol\omega
 &\longrightarrow \frac{I_L}{\pi^2 L}S_0.
\end{align}
Multiplying by the exact prefactors in \eqref{eq:gamma}, \eqref{eq:theta} proves \eqref{eq:limits} and completes Theorem~\ref{thm:main}. The ratio of the two limiting constants is
\((I_L/I_0)(S_0/S_1)/(4\pi L)\), consistent with the refined split bound since \(0<I_L\le I_0\), \(0<S_0\le S_1\).
The phase is nonzero for sufficiently large \(N\) in this construction even when the period is far shorter than the light-contact time. No causality violation follows: the fixed time envelope has the required overlap with its delayed copy. The construction does not assert that this small nonzero angle necessarily entangles noisy qubits.

\section{Relation to prior work and scope}
Perche \cite{Perche} derives the exact gapless-detector channel and field bi-distributions; its Sec.~VI.2 separates the Magnus cross phase and integrated-source Weyl phase, and its explicit bi-distribution calculations in Sec.~III employ Gaussian smearing. With the opposite sign of the wave operator in that convention, its retarded kernel is minus our positive-time kernel. Its gapless coherent factor and covariance agree with \eqref{eq:unitary}--\eqref{eq:channel} (arXiv version 6, Eqs.~(75)--(81), (85)--(90)); the integrated cross commutator vanishes here due to identical synchronous controls. We do not claim originality for those general operator formulas. Our use of exactly disjoint compact radial smears gives the common form-factor-square identity \eqref{eq:transfer}, through which the extra on-shell power of frequency yields the uniform phase--dephasing estimate, and allows the shrinking-profile example.
The ordered cross-current commutator and the separate Baker--Campbell--Hausdorff phase in the branch-source description of Di Biagio \emph{et al.} \cite{DiBiagio} (arXiv version 4, Appendix C, Eqs.~(97)--(99)) also distinguish causal time ordering from the full-source commutator. Their parametrically controlled, including massive, scalar model and circuit-light-contact question differ from the massless fixed-qubit joint-scale limit taken here. The above comparisons identify the relevant formalism and distinctions, not an exhaustive priority assertion.

The result uses full vacuum fluctuations and retarded propagation, exact longitudinal coupling, identical radial smears with strictly disjoint supports, and a fixed smooth compact envelope multiplied by a balanced synchronous square wave. The coupling, center separation and time horizon are fixed. It does not give a restriction for arbitrary pulse families, asynchronous controls, overlapping smears, direct interactions or varying couplings. Other field theories, a thermal state, gravitational constraints and actual experimental protocols are distinct problems. The demonstrated sharpness is a mathematical existence witness, conditional on its temporal overlap and chosen fixed profile, not a universal lower bound or a finite-phase bounded-noise sequence.

\paragraph{Reproducibility.}
The analytic continuum estimates above prove the theorem. The accompanying exact symbolic checks test the spherical integral, square-wave coefficients, weighted shell-distance distribution, its normalization and second moment, cosine transform and harmonic detuning slope. They do not replace the continuum proof.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, verification and manuscript preparation. The AI assistant contributed to mathematical arguments and drafted most of the manuscript. The companion verification scripts are retained with the reproducible source.

\end{document}